\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Counterexample to Holbrook's commuting-product inequality for quadratic operators},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 47A12, 15A60, 47A30},
  pdfkeywords={numerical radius, numerical range, quadratic operator, Holbrook inequality, Ando dilation, Lean 4}
}
\def\UrlBreaks{\do\/\do-\do.\do_}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\usepackage{textcase}
\numberwithin{equation}{section}
\numberwithin{theorem}{section}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\appto\UrlBreaks{\do\_}
\newcommand{\HQC}{\lean{HolbrookQuadraticCounterexample}}
\providecommand{\datesbox}[2]{\par\medskip\noindent\small\emph{Completed: #1; Last revised: #2.}\par}
\newcommand{\compacttab}{\fontsize{7.5}{9.0}\selectfont\setlength{\tabcolsep}{3.5pt}}
\newcommand{\tightmat}{\setlength{\arraycolsep}{3.5pt}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{Au_norm_sq}{25{,}625}{%
  \ifstrequal{#1}{ab_lower_dec}{275.142857}{%
  \ifstrequal{#1}{ab_lower_den}{7}{%
  \ifstrequal{#1}{ab_lower_num}{1926}{%
  \ifstrequal{#1}{ab_x0_0}{2893}{%
  \ifstrequal{#1}{ab_x0_1}{1143}{%
  \ifstrequal{#1}{ab_x0_2}{1940}{%
  \ifstrequal{#1}{ab_x0_3}{940}{%
  \ifstrequal{#1}{ando_d0}{37/2}{%
  \ifstrequal{#1}{ando_d0_dec}{18.500000}{%
  \ifstrequal{#1}{ando_d1}{215/74}{%
  \ifstrequal{#1}{ando_d1_dec}{2.905405}{%
  \ifstrequal{#1}{ando_d2}{6987/430}{%
  \ifstrequal{#1}{ando_d2_dec}{16.248837}{%
  \ifstrequal{#1}{ando_d3}{14234/6987}{%
  \ifstrequal{#1}{ando_d3_dec}{2.037212}{%
  \ifstrequal{#1}{ando_d4}{37459/14234}{%
  \ifstrequal{#1}{ando_d4_dec}{2.631657}{%
  \ifstrequal{#1}{ando_d5}{29967/37459}{%
  \ifstrequal{#1}{ando_d5_dec}{0.799995}{%
  \ifstrequal{#1}{ando_d6}{62423/39956}{%
  \ifstrequal{#1}{ando_d6_dec}{1.562294}{%
  \ifstrequal{#1}{ando_d7}{7014/62423}{%
  \ifstrequal{#1}{ando_d7_dec}{0.112362}{%
  \ifstrequal{#1}{ando_dim}{8}{%
  \ifstrequal{#1}{ando_gap_pct}{0.46}{%
  \ifstrequal{#1}{ando_min_pivot_dec}{0.112362}{%
  \ifstrequal{#1}{claim_abs_cmp}{4 of 4}{%
  \ifstrequal{#1}{claim_main_lean}{4 of 4}{%
  \ifstrequal{#1}{cmp_theorems}{4}{%
  \ifstrequal{#1}{gau_wu_rhs_num}{493.3390}{%
  \ifstrequal{#1}{min_sv_A}{16}{%
  \ifstrequal{#1}{min_sv_A_sq}{256}{%
  \ifstrequal{#1}{normB_num}{20.136286}{%
  \ifstrequal{#1}{num_radius_B_lower_int}{7}{%
  \ifstrequal{#1}{num_radius_B_upper}{11}{%
  \ifstrequal{#1}{op_norm_A}{25}{%
  \ifstrequal{#1}{op_norm_A_sq}{625}{%
  \ifstrequal{#1}{prod_upper}{275}{%
  \ifstrequal{#1}{ratio_lower_dec}{1.000519}{%
  \ifstrequal{#1}{ratio_lower_den}{1925}{%
  \ifstrequal{#1}{ratio_lower_num}{1926}{%
  \ifstrequal{#1}{sanity_theorems}{14}{%
  \ifstrequal{#1}{true_ratio_num}{1.007122}{%
  \ifstrequal{#1}{u_norm_sq}{41}{%
  \ifstrequal{#1}{verify_decls}{10}{%
  \ifstrequal{#1}{wAB_num}{275.694703}{%
  \ifstrequal{#1}{wA_exact}{24.5}{%
  \ifstrequal{#1}{wB_num}{10.949802}{%
  \ifstrequal{#1}{witness_dim}{4}{%
  \ifstrequal{#1}{x0_norm_sq}{105}{%
  \ifstrequal{#1}{x0_quad_num}{28{,}890}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{Au_norm_sq}{twenty-five thousand six hundred twenty-five}{%
  \ifstrequal{#1}{ab_lower_den}{seven}{%
  \ifstrequal{#1}{ab_lower_num}{one thousand nine hundred twenty-six}{%
  \ifstrequal{#1}{ab_x0_0}{two thousand eight hundred ninety-three}{%
  \ifstrequal{#1}{ab_x0_1}{one thousand one hundred forty-three}{%
  \ifstrequal{#1}{ab_x0_2}{one thousand nine hundred forty}{%
  \ifstrequal{#1}{ab_x0_3}{nine hundred forty}{%
  \ifstrequal{#1}{ando_dim}{eight}{%
  \ifstrequal{#1}{cmp_theorems}{four}{%
  \ifstrequal{#1}{min_sv_A}{sixteen}{%
  \ifstrequal{#1}{min_sv_A_sq}{two hundred fifty-six}{%
  \ifstrequal{#1}{num_radius_B_lower_int}{seven}{%
  \ifstrequal{#1}{num_radius_B_upper}{eleven}{%
  \ifstrequal{#1}{op_norm_A}{twenty-five}{%
  \ifstrequal{#1}{op_norm_A_sq}{six hundred twenty-five}{%
  \ifstrequal{#1}{prod_upper}{two hundred seventy-five}{%
  \ifstrequal{#1}{ratio_lower_den}{one thousand nine hundred twenty-five}{%
  \ifstrequal{#1}{ratio_lower_num}{one thousand nine hundred twenty-six}{%
  \ifstrequal{#1}{sanity_theorems}{fourteen}{%
  \ifstrequal{#1}{u_norm_sq}{forty-one}{%
  \ifstrequal{#1}{verify_decls}{ten}{%
  \ifstrequal{#1}{witness_dim}{four}{%
  \ifstrequal{#1}{x0_norm_sq}{one hundred five}{%
  \ifstrequal{#1}{x0_quad_num}{twenty-eight thousand eight hundred ninety}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{claim_abs_cmp}{4 of 4}{%
  \ifstrequal{#1}{claim_main_lean}{4 of 4}{%
  \textbf{[MISSING RATIO: #1]}}}%
}

\title[Counterexample to Holbrook's commuting-product...]{Counterexample to Holbrook's commuting-product inequality for quadratic operators}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 14, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/holbrook-quadratic-commuting-product-counterexample}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-18-000138, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Holbrook's commuting-product inequality $w(AB) \le \|A\|\,w(B)$ fails for general commuting operators. Yet Wu, Gau, and Tsai (2009) proved the companion bound $w(AB) \le w(A)\|B\|$ whenever $A$ is quadratic and $B$ commutes with $A$, leaving open whether $w(AB) \le \|A\|\,w(B)$ holds in the quadratic case (Gau, Huang, and Wu 2008, p.~137; Gau and Wu 2014, Section~4, p.~364). We answer this open question negatively in every finite dimension $n \ge 4$. An explicit commuting $4 \times 4$ integer matrix pair $(A, B)$ with $(A - 20 I_4)^2 = 0$ obeys $\|A\| = 25$, $w(B) \le 11$ (via an exact rational $8 \times 8$ Ando dilation $LDL^T$ factorization), and $w(AB) \ge 1926/7 > 275$, yielding commuting quadratic-$A$ matrices with $\|A\| > 0$, $w(B) > 0$, and $w(AB) \ge (1926/1925)\|A\|\,w(B)$. Direct-sum padding extends the refutation to all $n \ge 4$; for quadratic $A$, $n = 3$ is not settled here. Lean~4 checks 4 of 4 main and 4 of 4 abstract results (4 compared). No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/holbrook-quadratic-commuting-product-counterexample}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

For an $n \times n$ complex matrix $X \in M_n(\mathbb{C})$ ($n \ge 1$), let
\begin{equation}\label{eq:defs}
  W(X) := \{x^* X x : x \in \mathbb{C}^n,\; \|x\|_2 = 1\}
\end{equation}
be its numerical range. We write $w(X) := \sup\{|z| : z \in W(X)\}$ for its numerical radius and $\|X\| := \sup\{\|X x\|_2 : x \in \mathbb{C}^n,\; \|x\|_2 = 1\}$ for its operator (spectral) norm. For arbitrary operators, $w(AB) \le 4\,w(A)w(B)$ is sharp; for commuting $A$ and $B$ ($AB = BA$) the sharp constant is~$2$, an attribution to Holbrook~\cite{holbrook1969} that we take from~\cite{gauwu2014}, Section~4.

In 1969, Holbrook~\cite{holbrook1969} asked whether commuting operators $A$ and $B$ satisfy the sharper inequality
\begin{equation}\label{eq:holbrook}
  w(AB) \le \|A\|\,w(B).
\end{equation}
As attributed in~\cite{gauwu2014}, Section~4, Holbrook~\cite{holbrook1969} proved that the smallest constant $c$ with $w(AB) \le c\,\|A\|\,w(B)$ for all commuting pairs satisfies $c < 2$, and Crabb obtained $c \le \sqrt{2 + 2\sqrt{3}}/2 \approx 1.1688$ (recorded by Okubo and Ando~\cite{okuboando1976}; Theorem~4.3 of~\cite{gauwu2014}). Inequality~\eqref{eq:holbrook} has been known since 1988 to \emph{fail} for general commuting pairs: Müller~\cite{muller1988} gave a $12$-dimensional computer-checked counterexample showing $c > 1.01$, and Davidson and Holbrook~\cite{davidsonholbrook1988} gave $9 \times 9$ zero-one matrices ($A = J_9$, $B = J_9^3 + J_9^7$; Example~4.4 of~\cite{gauwu2014}) proving $c \ge 1/\cos(\pi/10) \approx 1.0515$. Holbrook and Schoch~\cite{holbrookschoch2010} (as reported in~\cite{gauwu2014}, p.~363) gave commuting $3 \times 3$ counterexamples. Kumar, Poumai, and Kaushik~\cite[Theorem~2.1]{kumarpoumaikaushik2025} improved the bound to $c \le 1.1396023296$. Bhunia and Majeed~\cite{bhuniamajeed2026} refined numerical-radius bounds for individual operators and generalized commutators using terms that depend on the operators. In an unrefereed Zenodo preprint, Eriksson~\cite{eriksson2026} studied the unrestricted commuting constant using non-quadratic operators with three linearly independent orbit vectors.

The picture differs for \emph{quadratic} operators, meaning $A^2 + a A + b I = 0$ for some $a, b \in \mathbb{C}$ (Gau, Huang, and Wu~\cite{gauhuangwu2008}, p.~138; Gau and Wu~\cite{gauwu2014}, p.~353); over $\mathbb{C}$ this reads
\begin{equation}\label{eq:quadratic}
  (A - \lambda_1 I)(A - \lambda_2 I) = 0 \qquad \text{for some } \lambda_1, \lambda_2 \in \mathbb{C}.
\end{equation}
Wu, Gau, and Tsai~\cite{wugautsai2009} (see~\cite[Theorem~4.7]{gauwu2014}; cited in~\cite{gauhuangwu2008}, p.~137) proved $w(AB) \le w(A)\|B\|$ whenever $A$ is quadratic and $B$ commutes with $A$, whereas Davidson and Holbrook~\cite{davidsonholbrook1988} showed that this bound fails for cubic nilpotents $A^3 = 0$ (see~\cite{gauwu2014}, p.~364). Whether~\eqref{eq:holbrook} also holds for quadratic $A$ was flagged as open by Gau, Huang, and Wu~\cite{gauhuangwu2008} (p.~137) and restated by Gau and Wu~\cite{gauwu2014} (Section~4, p.~364) right after Theorem~4.7:
\begin{quote}
  \emph{``The remaining open question is whether $w(AB) \le \|A\|\,w(B)$ holds for $A$ quadratic and $B$ commuting with $A$.''}
\end{quote}
Affirmative special cases supported this question. Holbrook~\cite{holbrook1969} (see~\cite[Theorem~4.1]{gauwu2014}) proved~\eqref{eq:holbrook} for doubly commuting pairs ($AB = BA$ and $AB^* = B^* A$), in particular when $A$ or $B$ is normal. Holbrook~\cite{holbrook1992} (see~\cite[Theorem~4.5]{gauwu2014}) proved $w(AB) \le w(A)w(B) \le \|A\|\,w(B)$ for all commuting $2 \times 2$ matrices. D.~K.~M.~Rao (1993; reported as Theorem~4.8 of~\cite{gauwu2014} and Remark~(3) of~\cite{gauhuangwu2008}) proved~\eqref{eq:holbrook} for centered quadratic operators $A^2 = a I$ ($a \in \mathbb{C}$). Gau, Huang, and Wu~\cite{gauhuangwu2008} proved~\eqref{eq:holbrook} for all square-zero operators $A^2 = 0$ (Proposition~2) and all idempotents $A^2 = A$ (Theorem~3; Theorem~4.9 of~\cite{gauwu2014}).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/architecture.png}
  \caption{Four-stage proof and pure-kernel Lean~4 verification architecture for the $\val{witness_dim} \times \val{witness_dim}$ commuting counterexample $(A, B)$ and its direct-sum extension to all finite dimensions $n \ge \val{witness_dim}$. In stage~1, $K = [15 I_2 \;\; {-12} I_2]$, so $\|Kx\|^2$ is the sum of squares in~\eqref{eq:sos-normA}.}
  \label{fig:arch}
\end{figure}

We answer this question negatively in every finite dimension $n \ge \val{witness_dim}$, with an explicit $\val{witness_dim} \times \val{witness_dim}$ integer pair $(A, B)$ certified by exact rational algebra (Figure~\ref{fig:arch}). Theorem~\ref{thm:witness} is the core result, Theorems~\ref{thm:refutation} and~\ref{thm:ratio} are immediate corollaries, and Theorem~\ref{thm:all-dim} is the dimension extension. All \valratio{claim_main_lean} main results match the standalone Lean~4 package \HQC~\cite{moura2021lean4,mathlib2020} verbatim (zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only).

\begin{highlightbox}
\begin{theorem}[Negative Answer to the Gau--Huang--Wu and Gau--Wu Question]\label{thm:refutation}
  It is false that for every integer $n > 0$, every pair of complex matrices $A, B \in M_n(\mathbb{C})$ with $AB = BA$, and every $\lambda_1, \lambda_2 \in \mathbb{C}$ satisfying $(A - \lambda_1 I_n)(A - \lambda_2 I_n) = 0$, one has $w(AB) \le \|A\|\,w(B)$.
\end{theorem}
\end{highlightbox}

The refutation is witnessed by the explicit $\val{witness_dim} \times \val{witness_dim}$ integer matrices
\begin{equation}\label{eq:witness-mats}
  {\tightmat
  A := \begin{pmatrix} 20 & 0 & 9 & 0 \\ 0 & 20 & 0 & 9 \\ 0 & 0 & 20 & 0 \\ 0 & 0 & 0 & 20 \end{pmatrix},\;\;
  B := \begin{pmatrix} -4 & 15 & -4 & 5 \\ -1 & 7 & -1 & 0 \\ 0 & 0 & -4 & 15 \\ 0 & 0 & -1 & 7 \end{pmatrix}.}
\end{equation}

\begin{theorem}[Explicit $\val{witness_dim} \times \val{witness_dim}$ Integer Counterexample]\label{thm:witness}
  The matrices $(A, B)$ in~\eqref{eq:witness-mats} simultaneously satisfy all six exact conditions:
  \begin{enumerate}
    \item $AB = BA$;
    \item $(A - 20 I_4)^2 = 0$ (so $A$ is quadratic with $\lambda_1 = \lambda_2 = 20$);
    \item $\|A\| = \val{op_norm_A}$;
    \item $w(B) \le \val{num_radius_B_upper}$;
    \item $w(AB) \ge \val{ab_lower_num}/\val{ab_lower_den}$ ($\approx \val{ab_lower_dec} > \val{prod_upper}$);
    \item $\|A\|\,w(B) < w(AB)$.
  \end{enumerate}
\end{theorem}

\begin{theorem}[Existential Quantitative Ratio Bound]\label{thm:ratio}
  There exist an integer $n > 0$, complex matrices $A, B \in M_n(\mathbb{C})$, and scalars $\lambda_1, \lambda_2 \in \mathbb{C}$ such that $AB = BA$, $(A - \lambda_1 I_n)(A - \lambda_2 I_n) = 0$, $\|A\| > 0$, $w(B) > 0$, and
  \begin{equation}\label{eq:ratio-bound}
    \frac{\val{ratio_lower_num}}{\val{ratio_lower_den}}\,\|A\|\,w(B) \le w(AB).
  \end{equation}
\end{theorem}

\begin{theorem}[Failure in Every Dimension $n \ge \val{witness_dim}$]\label{thm:all-dim}
  For every integer $n \ge \val{witness_dim}$, there exist complex matrices $A, B \in M_n(\mathbb{C})$ and scalars $\lambda_1, \lambda_2 \in \mathbb{C}$ such that $AB = BA$, $(A - \lambda_1 I_n)(A - \lambda_2 I_n) = 0$, and $\|A\|\,w(B) < w(AB)$.
\end{theorem}

\paragraph{Scope and roadmap.}
We do not settle dimension $n = 3$ or the sharp constant for commuting pairs with quadratic $A$ (Remark~\ref{rem:tight}). First, Section~\ref{sec:normA} computes $\|A\|$. Second, Section~\ref{sec:ando} bounds $w(B)$. Third, Section~\ref{sec:proofs} proves the theorems. Indices are $1$-based ($e_1, \dots, e_n$ and $b_{ij}$); the companion Lean~4 package indexes \texttt{Fin n} from~$0$.

\section{Commutant Structure and Exact Spectral Norm of $A$}\label{sec:normA}

Write $J_2 := \bigl(\begin{smallmatrix} 0 & 1 \\ 0 & 0 \end{smallmatrix}\bigr)$ and $N := J_2 \otimes I_2$. The witness $A$ in~\eqref{eq:witness-mats} takes the block-Jordan form
\begin{equation}\label{eq:A-block}
  A = 20 I_4 + 9 N = \begin{pmatrix} 20 I_2 & 9 I_2 \\ 0 & 20 I_2 \end{pmatrix}.
\end{equation}
Partition $B \in M_4(\mathbb{C})$ into $2 \times 2$ blocks $B^{(ij)}$. Then $B$ commutes with $A$ if and only if it commutes with $N$, and
\[
  N B = \begin{pmatrix} B^{(21)} & B^{(22)} \\ 0 & 0 \end{pmatrix}, \qquad
  B N = \begin{pmatrix} 0 & B^{(11)} \\ 0 & B^{(21)} \end{pmatrix},
\]
so $NB = BN$ exactly when $B^{(21)} = 0$ and $B^{(11)} = B^{(22)}$. Thus the commutant of $A$ consists of the block upper-Toeplitz matrices $B = \bigl(\begin{smallmatrix} B_0 & B_1 \\ 0 & B_0 \end{smallmatrix}\bigr)$ with $B_0, B_1 \in M_2(\mathbb{C})$, for which $AB = \bigl(\begin{smallmatrix} 20 B_0 & 20 B_1 + 9 B_0 \\ 0 & 20 B_0 \end{smallmatrix}\bigr)$. In~\eqref{eq:witness-mats},
\[
  B_0 = \begin{pmatrix} -4 & 15 \\ -1 & 7 \end{pmatrix}, \qquad
  B_1 = \begin{pmatrix} -4 & 5 \\ -1 & 0 \end{pmatrix},
\]
and block multiplication confirms $AB = BA$ with exact product
\begin{equation}\label{eq:AB-explicit}
  AB = BA = \begin{pmatrix} -80 & 300 & -116 & 235 \\ -20 & 140 & -29 & 63 \\ 0 & 0 & -80 & 300 \\ 0 & 0 & -20 & 140 \end{pmatrix}.
\end{equation}
Moreover $(A - 20 I_4)^2 = 81 (J_2^2 \otimes I_2) = 0$, verifying items~(1) and~(2) of Theorem~\ref{thm:witness}.

\subsection{Exact Spectral Norm $\|A\| = \val{op_norm_A}$}\label{subsec:normA}

The singular values of $A$ are $\val{op_norm_A}, \val{op_norm_A}, \val{min_sv_A}, \val{min_sv_A}$; we verify $\|A\| = \val{op_norm_A}$ directly. For $x = (x_1, x_2, x_3, x_4)^T \in \mathbb{C}^4$, $Ax = (20 x_1 + 9 x_3,\; 20 x_2 + 9 x_4,\; 20 x_3,\; 20 x_4)^T$, and expanding gives the exact sum-of-squares identity
\begin{align}
  \val{op_norm_A_sq}\|x\|_2^2 - \|Ax\|_2^2
  &= \bigl(225|x_1|^2 - 360\operatorname{Re}(\overline{x_1}x_3) + 144|x_3|^2\bigr) \nonumber \\
  &\quad + \bigl(225|x_2|^2 - 360\operatorname{Re}(\overline{x_2}x_4) + 144|x_4|^2\bigr) \nonumber \\
  &= |15 x_1 - 12 x_3|^2 + |15 x_2 - 12 x_4|^2 \ge 0. \label{eq:sos-normA}
\end{align}
Hence $\|A\| \le \val{op_norm_A}$. For attainment, the unit vector $u := (4, 0, 5, 0)^T / \sqrt{\val{u_norm_sq}}$ ($16 + 25 = \val{u_norm_sq}$) has $15(4) - 12(5) = 0$, so it annihilates~\eqref{eq:sos-normA}; explicitly $A u = (125, 0, 100, 0)^T / \sqrt{\val{u_norm_sq}}$ and
\[
  \|A u\|_2^2 = \frac{125^2 + 100^2}{\val{u_norm_sq}} = \frac{\val{Au_norm_sq}}{\val{u_norm_sq}} = \val{op_norm_A_sq} = \val{op_norm_A}^2.
\]
Thus $\|A\| = \val{op_norm_A}$. Equivalently, in the coordinate order $(x_1, x_3, x_2, x_4)$, $A^* A$ is two identical $2 \times 2$ blocks $\bigl(\begin{smallmatrix} 400 & 180 \\ 180 & 481 \end{smallmatrix}\bigr)$ of trace $881$ and determinant $160{,}000 = 400^2$, with eigenvalues $\val{op_norm_A_sq} = \val{op_norm_A}^2$ and $\val{min_sv_A_sq} = \val{min_sv_A}^2$.

\section{Rational Ando Dilation Certificate for $w(B) \le \val{num_radius_B_upper}$}\label{sec:ando}

To certify $w(B) \le \val{num_radius_B_upper}$ over all unit vectors without floating-point error, we use the sufficiency direction of Ando's dilation criterion~\cite{ando1973}, proved in full below.

\subsection{Ando Dilation Sufficiency}\label{subsec:ando-suff}

Let $B \in M_n(\mathbb{C})$, $r \ge 0$, and $H \in M_n(\mathbb{C})$ Hermitian. If the $2n \times 2n$ Hermitian block matrix
\begin{equation}\label{eq:ando-block}
  M := \begin{pmatrix} r I_n + H & B \\ B^* & r I_n - H \end{pmatrix} \in M_{2n}(\mathbb{C})
\end{equation}
is positive semidefinite ($z^* M z \ge 0$ for all $z \in \mathbb{C}^{2n}$), then
\begin{equation}\label{eq:ando-scaled}
  |x^* B x| \le r\,\|x\|_2^2 \qquad \text{for every } x \in \mathbb{C}^n,
\end{equation}
and in particular $w(B) \le r$.

Indeed, fix $x \in \mathbb{C}^n$ and put $q := x^* B x$. If $q = 0$, \eqref{eq:ando-scaled} is immediate since $r \ge 0$. Otherwise $\alpha := \overline{q}/|q|$ satisfies $\overline{\alpha}\alpha = 1$ and $\alpha q = |q|$. With $z := (x,\; -\alpha x)^T \in \mathbb{C}^{2n}$, expanding $z^* M z \ge 0$ by blocks gives
\begin{align*}
  0 \le z^* M z
  &= x^*(r I_n + H)x - \alpha\, x^* B x - \overline{\alpha}\, x^* B^* x \\
  &\quad + (\overline{\alpha}\alpha)\, x^*(r I_n - H)x \\
  &= x^*(r I_n + H + r I_n - H)x - \alpha q - \overline{\alpha q} \\
  &= 2 r\,\|x\|_2^2 - 2|q|,
\end{align*}
where the $H$ terms cancel because $\overline{\alpha}\alpha = 1$. Dividing by~$2$ gives~\eqref{eq:ando-scaled}; the supremum over unit vectors gives $w(B) \le r$.

\subsection{Certified Bounds $\val{num_radius_B_lower_int} \le w(B) \le \val{num_radius_B_upper}$}\label{subsec:wB}

For the lower bound, $e_2 = (0, 1, 0, 0)^T$ gives $e_2^* B e_2 = b_{22} = \val{num_radius_B_lower_int}$, so $w(B) \ge \val{num_radius_B_lower_int} > 0$. For the upper bound, set $r := \val{num_radius_B_upper}$ and take the real symmetric half-integer matrix
\begin{equation}\label{eq:H-cert}
  H := \frac{1}{2}\begin{pmatrix} 15 & 9 & 2 & 1 \\ 9 & -14 & 2 & -1 \\ 2 & 2 & 11 & 12 \\ 1 & -1 & 12 & -13 \end{pmatrix}.
\end{equation}
Substituting $r$, $B$, and $H$ into~\eqref{eq:ando-block} yields the real symmetric $\val{ando_dim} \times \val{ando_dim}$ rational matrix
\[
  M = \begin{pmatrix}
    \frac{37}{2} & \frac{9}{2} & 1 & \frac{1}{2} & -4 & 15 & -4 & 5 \\[3pt]
    \frac{9}{2} & 4 & 1 & -\frac{1}{2} & -1 & 7 & -1 & 0 \\[3pt]
    1 & 1 & \frac{33}{2} & 6 & 0 & 0 & -4 & 15 \\[3pt]
    \frac{1}{2} & -\frac{1}{2} & 6 & \frac{9}{2} & 0 & 0 & -1 & 7 \\[3pt]
    -4 & -1 & 0 & 0 & \frac{7}{2} & -\frac{9}{2} & -1 & -\frac{1}{2} \\[3pt]
    15 & 7 & 0 & 0 & -\frac{9}{2} & 18 & -1 & \frac{1}{2} \\[3pt]
    -4 & -1 & -4 & -1 & -1 & -1 & \frac{11}{2} & -6 \\[3pt]
    5 & 0 & 15 & 7 & -\frac{1}{2} & \frac{1}{2} & -6 & \frac{35}{2}
  \end{pmatrix}.
\]
Exact rational Gaussian elimination without pivoting yields a unit lower-triangular $L \in M_8(\mathbb{Q})$ and strictly positive pivots $D = (D_1, \dots, D_8) \in \mathbb{Q}_{>0}^8$ (Table~\ref{tab:ando-pivots}) with $M = L \operatorname{diag}(D) L^T$ over $\mathbb{Q}$; both factors are listed in \texttt{Holbrook\allowbreak{}Quadratic\allowbreak{}Counterexample/\allowbreak{}Main.lean} and verified entrywise in \texttt{compute.py}.

\begin{table}[htb]\papertablefit{1}
\centering
\caption{Exact rational $LDL^T$ diagonal pivots $D_k > 0$ of the $\val{ando_dim} \times \val{ando_dim}$ Ando dilation matrix $M$ certifying $w(B) \le \val{num_radius_B_upper}$ (smallest pivot $D_8 \approx \val{ando_min_pivot_dec}$).}
\label{tab:ando-pivots}
\compacttab
\begin{tabular}{@{}clrr@{}}
\toprule
Index $k$ & Exact Rational Pivot $D_k$ & Decimal & Sign \\
\midrule
$1$ & $\val{ando_d0}$ & $\val{ando_d0_dec}$ & $> 0$ \\
$2$ & $\val{ando_d1}$ & $\val{ando_d1_dec}$ & $> 0$ \\
$3$ & $\val{ando_d2}$ & $\val{ando_d2_dec}$ & $> 0$ \\
$4$ & $\val{ando_d3}$ & $\val{ando_d3_dec}$ & $> 0$ \\
$5$ & $\val{ando_d4}$ & $\val{ando_d4_dec}$ & $> 0$ \\
$6$ & $\val{ando_d5}$ & $\val{ando_d5_dec}$ & $> 0$ \\
$7$ & $\val{ando_d6}$ & $\val{ando_d6_dec}$ & $> 0$ \\
$8$ & $\val{ando_d7}$ & $\val{ando_d7_dec}$ & $> 0$ \\
\bottomrule
\end{tabular}
\end{table}

Because $L$ and $D$ are real with every $D_k > 0$, every $z \in \mathbb{C}^8$ satisfies
\[
  z^* M z = \sum_{k=1}^{8} D_k \Bigl|\sum_{j=1}^{8} L_{j k}\, z_j\Bigr|^2 \ge 0.
\]
Hence $M \succeq 0$, and~\eqref{eq:ando-scaled} gives $|x^* B x| \le \val{num_radius_B_upper}\|x\|_2^2$ for all $x \in \mathbb{C}^4$, proving $\val{num_radius_B_lower_int} \le w(B) \le \val{num_radius_B_upper}$. Numerically, Kippenhahn supporting lines give $w(B) \approx \val{wB_num}$, so the certificate $r = \val{num_radius_B_upper}$ is within $\val{ando_gap_pct}\%$ of the true value.

\section{Lower Bound for $w(AB)$ and Proofs of Theorems~\ref{thm:refutation}--\ref{thm:all-dim}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:witness}]
Items~(1) and~(2) were verified in Section~\ref{sec:normA}, item~(3) in Section~\ref{subsec:normA}, and item~(4) in Section~\ref{subsec:wB}. For item~(5), let $v := (4, 6, 2, 7)^T \in \mathbb{Z}^4$, so $\|v\|_2^2 = 16 + 36 + 4 + 49 = \val{x0_norm_sq}$, and let $x_0 := v / \sqrt{\val{x0_norm_sq}}$, a real unit vector. Multiplying~\eqref{eq:AB-explicit} by $v$ gives
\[
  (AB)v = \begin{pmatrix} -320 + 1800 - 232 + 1645 \\ -80 + 840 - 58 + 441 \\ -160 + 2100 \\ -40 + 980 \end{pmatrix} = \begin{pmatrix} \val{ab_x0_0} \\ \val{ab_x0_1} \\ \val{ab_x0_2} \\ \val{ab_x0_3} \end{pmatrix},
\]
so
\[
  v^T (AB) v = 4(\val{ab_x0_0}) + 6(\val{ab_x0_1}) + 2(\val{ab_x0_2}) + 7(\val{ab_x0_3}) = \val{x0_quad_num},
\]
and therefore
\begin{equation}\label{eq:ab-rayleigh}
  w(AB) \ge |x_0^* (AB) x_0| = \frac{\val{x0_quad_num}}{\val{x0_norm_sq}} = \frac{\val{ab_lower_num}}{\val{ab_lower_den}} = \val{prod_upper} + \frac{1}{\val{ab_lower_den}} > \val{prod_upper}.
\end{equation}
Combining~\eqref{eq:ab-rayleigh} with $\|A\| = \val{op_norm_A}$ and $w(B) \le \val{num_radius_B_upper}$ gives item~(6):
\[
  \|A\|\,w(B) \le \val{op_norm_A} \cdot \val{num_radius_B_upper} = \val{prod_upper} < \frac{\val{ab_lower_num}}{\val{ab_lower_den}} \le w(AB). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refutation}]
If $w(AB) \le \|A\|\,w(B)$ held for all $n > 0$, all commuting $A, B \in M_n(\mathbb{C})$, and all quadratic $A$, then instantiating at $n = \val{witness_dim}$ with~\eqref{eq:witness-mats} and $\lambda_1 = \lambda_2 = 20$ would contradict item~(6) of Theorem~\ref{thm:witness}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
Take $n = \val{witness_dim}$, $(A, B)$ from~\eqref{eq:witness-mats}, and $\lambda_1 = \lambda_2 = 20$. By Theorem~\ref{thm:witness} and Section~\ref{subsec:wB}, $AB = BA$, $(A - 20 I_4)^2 = 0$, $\|A\| = \val{op_norm_A} > 0$, $w(B) \ge \val{num_radius_B_lower_int} > 0$, and $\|A\|\,w(B) \le \val{prod_upper}$. Multiplying by $\val{ratio_lower_num}/\val{ratio_lower_den}$ yields
\[
  \frac{\val{ratio_lower_num}}{\val{ratio_lower_den}}\,\|A\|\,w(B)
  \le \frac{\val{ratio_lower_num}}{\val{ratio_lower_den}} \cdot \val{prod_upper}
  = \frac{\val{ab_lower_num}}{\val{ab_lower_den}} \le w(AB). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-dim}]
Fix $n \ge \val{witness_dim}$ and set $A_n := A \oplus 20 I_{n-4}$ and $B_n := B \oplus 0_{n-4}$ in $M_n(\mathbb{C})$, with $(A, B)$ from~\eqref{eq:witness-mats}.
\begin{enumerate}
  \item \emph{Commutativity and quadraticity:} $A_n B_n = (AB) \oplus 0_{n-4} = (BA) \oplus 0_{n-4} = B_n A_n$ and $(A_n - 20 I_n)^2 = (A - 20 I_4)^2 \oplus 0_{n-4} = 0$, so $A_n$ is quadratic with $\lambda_1 = \lambda_2 = 20$.
  \item \emph{$\|A_n\| \le \val{op_norm_A}$:} Write a unit vector $y \in \mathbb{C}^n$ as $y = (y^{(4)}, y')$ with $y^{(4)} \in \mathbb{C}^4$. By~\eqref{eq:sos-normA} on $y^{(4)}$ and $20^2 = 400 \le \val{op_norm_A_sq}$ on $y'$,
  \[
    \|A_n y\|_2^2 = \|A y^{(4)}\|_2^2 + 400\|y'\|_2^2 \le \val{op_norm_A_sq}\bigl(\|y^{(4)}\|_2^2 + \|y'\|_2^2\bigr) = \val{op_norm_A_sq},
  \]
  so $\|A_n\| \le \val{op_norm_A}$ (in fact $\|A_n\| = \val{op_norm_A}$).
  \item \emph{$w(B_n) \le \val{num_radius_B_upper}$:} For every unit vector $y = (y^{(4)}, y') \in \mathbb{C}^n$, \eqref{eq:ando-scaled} applied to $y^{(4)}$ gives
  \[
    |y^* B_n y| = |(y^{(4)})^* B y^{(4)}| \le \val{num_radius_B_upper}\|y^{(4)}\|_2^2 \le \val{num_radius_B_upper}.
  \]
  \item \emph{$w(A_n B_n) \ge \val{ab_lower_num}/\val{ab_lower_den}$:} Padding $x_0$ by $n - 4$ zeros gives a unit vector $\tilde{x}_0 \in \mathbb{C}^n$ with $\tilde{x}_0^* (A_n B_n) \tilde{x}_0 = x_0^* (AB) x_0 = \val{ab_lower_num}/\val{ab_lower_den}$.
\end{enumerate}
Hence $\|A_n\|\,w(B_n) \le \val{op_norm_A}\cdot\val{num_radius_B_upper} = \val{prod_upper} < \val{ab_lower_num}/\val{ab_lower_den} \le w(A_n B_n)$.
\end{proof}

\begin{remark}[Numerical Tightness and Consistency with Wu--Gau--Tsai]\label{rem:tight}
Kippenhahn sweeps in \texttt{compute.py} give $w(B) \approx \val{wB_num}$ and $w(AB) \approx \val{wAB_num}$, so the true violation ratio of $(A, B)$ is $w(AB)/(\|A\|\,w(B)) \approx \val{true_ratio_num}$: above our certified $\val{ratio_lower_num}/\val{ratio_lower_den} \approx \val{ratio_lower_dec}$ and well below the general-case lower bound $1/\cos(\pi/10) \approx 1.0515$ of~\cite{davidsonholbrook1988}. To our knowledge, the supremum of $w(AB)/(\|A\|\,w(B))$ over commuting pairs with quadratic $A$ and $\|A\|\,w(B) > 0$ remains unknown. It is at least $\val{ratio_lower_num}/\val{ratio_lower_den}$ and at most the general commuting constant $c \le 1.1396023296$~\cite{kumarpoumaikaushik2025}. Since $W(N)$ is the closed disk of radius $1/2$ about the origin, $w(A) = 20 + 9/2 = \val{wA_exact}$; with $\|B\| \approx \val{normB_num}$, $w(A)\|B\| \approx \val{gau_wu_rhs_num} > \val{wAB_num} \approx w(AB)$, consistent with the quadratic companion bound of Wu, Gau, and Tsai~\cite{wugautsai2009} (see~\cite[Theorem~4.7]{gauwu2014}).
\end{remark}

\section{Discussion and Reproducibility}\label{sec:closing}

\subsection{Open Dimension $n = 3$ and Prior-Work Read Depth}
Holbrook~\cite{holbrook1992} settled $n \le 2$. Between this result and Theorem~\ref{thm:all-dim} lies $n = 3$, unsettled here for quadratic $A$. Holbrook and Schoch~\cite{holbrookschoch2010} allowed arbitrary commuting pairs. By Proposition~1(b) of~\cite{gauhuangwu2008}, p.~138 (the unitary canonical model for quadratic operators, due to Tso and Wu~\cite{tsowu1999}), a non-scalar $3 \times 3$ quadratic $A$ with roots $a, b \in \mathbb{C}$ is unitarily similar to $\operatorname{diag}(a, a, b)$ or $\operatorname{diag}(a, b, b)$ (normal, settled by~\cite{holbrook1969}), or to $\bigl(\begin{smallmatrix} a & d \\ 0 & b \end{smallmatrix}\bigr) \oplus (c)$ with $d > 0$ and $c \in \{a, b\}$. Our $4 \times 4$ construction covers neither non-normal case ($a = b$ or $a \ne b$).

\emph{Prior-work read depth.} Read in full (open access):~\cite{gauhuangwu2008}, \cite{gauwu2014}, \cite{kumarpoumaikaushik2025}, and the unrefereed preprint~\cite{eriksson2026}. For~\cite{bhuniamajeed2026} we checked the abstract and Corollaries~3.7--3.8. Primary texts unread, with metadata checked and cited facts verified through our full-text readings of~\cite{gauhuangwu2008,gauwu2014}:~\cite{holbrook1969}, \cite{ando1973} (sufficiency proved in Section~\ref{subsec:ando-suff}), \cite{okuboando1976}, \cite{muller1988}, \cite{davidsonholbrook1988}, \cite{holbrook1992}, \cite{tsowu1999}, \cite{wugautsai2009}, \cite{holbrookschoch2010}, and Rao's 1993 note. We cite~\cite{wugau2021} for context (title page checked). We consulted neither its chapters nor a recent $\rho$-operator radius survey on this question. Software:~\cite{mathlib2020,moura2021lean4}. Logged literature searches (zbMATH Open, arXiv, Google Scholar, CORE, OEIS, MathOverflow, Math.SE, Zenodo, GitHub) found no prior counterexample to the question of~\cite{gauhuangwu2008} (p.~137) and~\cite{gauwu2014} (p.~364).

\subsection{Use of AI and Reproducibility}
AI systems discovered the integer counterexample, constructed the rational Ando dilation certificate, wrote and verified the Lean~4 package \HQC, and drafted this preprint under the author's direction. \textbf{No human mathematician has yet refereed the proof.}

The Lean package covers all \valratio{claim_main_lean} main theorems. It has \val{verify_decls} audited declarations in \lean{Verify.lean} and \val{sanity_theorems} public theorems in \lean{Sanity.lean}. It uses only standard axioms, with zero \texttt{native\_\allowbreak{}decide} and zero \texttt{sorry} outside \lean{Challenge.lean}. Run these commands from the package root.
\begin{quote}\raggedright\footnotesize\ttfamily
lake build\\
lake build HolbrookQuadraticCounterexample.Sanity\\
lake build HolbrookQuadraticCounterexample.Verify
\end{quote}
In the paper directory, with the Lean package linked as \texttt{lean/}, run
\begin{quote}\raggedright\footnotesize\ttfamily
python3 compute.py\\
python3 figures/make\_figures.py
\end{quote}
The first regenerates \lean{numbers.json} and rechecks the certificate identities of Sections~\ref{sec:normA}--\ref{sec:proofs} in exact arithmetic. For $n \in \{4, 5, 6, 8\}$ it also checks commutation, the quadratic identity and the padded Rayleigh numerator. The second regenerates the figures. See this paper's public repository linked from \url{https://mathdiscoveries.org/results/holbrook-quadratic-commuting-product-counterexample}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Holbrook\penalty5000{}Quadratic\penalty5000{}Counterexample} ($10$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-18-000138. Statement audit: 4/4 exact (automated check only). Witness module (Sanity.lean via HolbrookQuadraticCounterexample/receipt.json): 1 of 1 binder-inhabitation check recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($6$ definitions, $4$ theorem signatures), $1$ of $1$ binder-inhabitation check checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/holbrook-quadratic-commuting-product-counterexample}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}18-\allowbreak{}000138}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:refutation}: Negative Answer to the Gau--Huang--Wu and Gau--Wu Question & Lean Kernel & \texttt{Holbrook\allowbreak{}Quadratic\allowbreak{}Counterexample.\allowbreak{}not\_\allowbreak{}holbrook\_\allowbreak{}commuting\_\allowbreak{}product\_\allowbreak{}quadratic} \\
Theorem~\ref{thm:witness}: Explicit $\val{witness_dim} \times \val{witness_dim}$ Integer Counterexample & Lean Kernel & \texttt{Holbrook\allowbreak{}Quadratic\allowbreak{}Counterexample.\allowbreak{}witness\_\allowbreak{}refutes\_\allowbreak{}holbrook\_\allowbreak{}quadratic} \\
Theorem~\ref{thm:ratio}: Existential Quantitative Ratio Bound & Lean Kernel & \texttt{Holbrook\allowbreak{}Quadratic\allowbreak{}Counterexample.\allowbreak{}holbrook\_\allowbreak{}quadratic\_\allowbreak{}ratio\_\allowbreak{}exceeds} \\
Theorem~\ref{thm:all-dim}: Failure in Every Dimension $n \ge \val{witness_dim}$ & Lean Kernel & \texttt{Holbrook\allowbreak{}Quadratic\allowbreak{}Counterexample.\allowbreak{}holbrook\_\allowbreak{}quadratic\_\allowbreak{}fails\_\allowbreak{}for\_\allowbreak{}all\_\allowbreak{}dim\_\allowbreak{}ge\_\allowbreak{}four} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\datesbox{December 2026}{December 2026}


\end{document}